\ifdefined\pdftrailerid\pdftrailerid{}\fi
\documentclass[11pt,a4paper]{article}

\usepackage[T1]{fontenc}
\usepackage[english]{babel}
\usepackage{lmodern,mathtools,amssymb,amsthm}
\usepackage[top=24mm,bottom=24mm,left=25mm,right=25mm,headheight=14pt]{geometry}
\usepackage[expansion=false]{microtype}
\usepackage{xcolor,fancyhdr}
\definecolor{ink}{RGB}{17,62,94}
\definecolor{link}{RGB}{11,83,103}
\usepackage[colorlinks,linkcolor=ink,citecolor=link,urlcolor=link,
            bookmarksnumbered=true,bookmarksopen=false,pdfdisplaydoctitle=true]{hyperref}
\usepackage{bookmark}
\newcommand{\printdoi}[1]{\href{https://doi.org/#1}{doi:\,\nolinkurl{#1}}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:\,\nolinkurl{#1}}}
\hypersetup{pdftitle={One more vertex in the projective norm graph},pdfauthor={Bernardo Quintero}}
\newtheorem{thm}{Theorem}
\newtheorem{cor}[thm]{Corollary}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newcommand{\F}{\mathbf F}
\newcommand{\PP}{\mathbf P}
\DeclareMathOperator{\rk}{rank}
\DeclareMathOperator{\ex}{ex}
\title{One more vertex in the projective norm graph}
\author{Bernardo Quintero\quad
  \href{https://orcid.org/0009-0001-4667-150X}{\small ORCID 0009-0001-4667-150X}}
\date{\small 29 December 2026}
\begin{document}
\maketitle
\begin{abstract}
In the projective norm graph of extension degree $d$, any $d+1$ vertices
have at most $d!$ common neighbours. We show that adding one more vertex
lowers this bound by at least a third, in every characteristic and for
every $d\ge3$. In particular the quartic graph contains no $K_{6,17}$,
whereas it contains $K_{6,16}$ for infinitely many field orders.
The exclusion improves the known lower-bound exponent for four bipartite
Tur\'an numbers. The proof keeps track of one extra equation as the
norm splits into linear factors. The order in which we use the other
equations can change after each restriction.
\end{abstract}

\section{The extra vertex}

Let $q$ be a prime power, $K=\F_q$, $E=\F_{q^d}$ and $N=N_{E/K}$.
The projective norm graph of Alon, R\'onyai and Szab\'o~\cite{ARS}
has vertex set $E\times K^\times$. Two distinct vertices $(x,a)$
and $(y,b)$ are adjacent when $N(x+y)=ab$. Write $\ex(n,H)$ for
the maximum number of edges in a simple $n$-vertex graph with no copy
of $H$.

The classical bound on the common neighbourhood of $d+1$ vertices
is $d!$. What does one further vertex cost? For $d=3$,
Ball and Pepe~\cite[Theorem~2.4]{BP12} excluded $K_{5,5}$ for $q\ge7$.
For $d\ge3$ their general result~\cite[Theorem~2.6]{BP16} bounds the
common neighbourhood of $d+2$ distinct vertices by $d!-2$ when
$q\ge d!+1$.
See also the discussion of larger part sizes in
Bayer, M\'esz\'aros, R\'onyai and Szab\'o~\cite{BMRS}.
We show that the proportion saved in the cubic case persists in all
higher degrees.

\begin{thm}\label{thm:main}
For every $d\ge3$ and every prime power $q$, any $d+2$ distinct vertices
of the projective norm graph have at most $2d!/3$ common neighbours.
\end{thm}

\begin{cor}\label{cor:six}
For every fixed $t\ge17$,
\[
             \ex(n,K_{6,t})\ \ge\ (1/2-o(1))\,n^{9/5}.
\]
\end{cor}
\begin{proof}
Take $d=4$. The graph has $n_q=q^4(q-1)$ vertices, each of
degree $q^4-1$ or $q^4-2$, since one choice of direction gives zero
norm and at most one gives a loop. Six vertices have at most sixteen
common neighbours. By the prime number theorem we can choose a prime
$q\le n^{1/5}$ with $q\sim n^{1/5}$. Add isolated vertices.
\end{proof}

The bound is sharp in degree four. The example uses six directions
defined over a small field and a single polynomial encoding all of
their common neighbours over a larger field.

\begin{thm}\label{thm:sharp}
If $q=7^{15m}$ with $m$ a positive odd integer, the largest common
neighbourhood of six distinct vertices of the quartic projective
norm graph has size sixteen.
\end{thm}

For comparison, the $H$-free process of Bohman and
Keevash~\cite[Theorem~1.1]{BK} gives
\[
  \ex(n,K_{6,t})=\Omega_t\bigl(n^{\,2-(t+4)/(6t-1)}
                               (\log n)^{1/(6t-1)}\bigr).
\]
Indeed $K_{6,t}$ is strictly $2$-balanced, as $(ab-1)/(a+b-2)$ is
strictly increasing in each variable for $a,b\ge2$, and stars have
$2$-density one. The gain in the exponent in Corollary~\ref{cor:six}
is $(21-t)/(5(6t-1))$ for $17\le t\le20$. At $t=21$ the process
already gives the same power with an additional logarithmic factor.

\paragraph{Proof idea.}
Each prescribed vertex gives an equation which splits into a product
of $d$ linear forms after extending the field. Section~\ref{sec:evaluation} turns the
neighbourhood problem into a rank estimate for multiplication by one
extra product. In Section~\ref{sec:filter} we use the factors of a prescribed product
to restrict the other equations one coordinate at a time. The familiar
dimension $d!$ survives in a sum of smaller dimensions. The point is
that we can still see the extra multiplication on each summand.
Section~\ref{sec:inequivalent} chooses the order of elimination to keep distinct
configurations on projective lines distinct. When two configurations
agree from the outset, Section~\ref{sec:group} instead groups conjugate coordinates
and counts the rational directions in each group. Section~\ref{sec:sharp} gives
the matching example for degree four.

\section{Turning common neighbours into a rank}\label{sec:evaluation}

Use a bipartite graph whose two parts are copies of $\PP^1(E)\times K^\times$.
Choose a nonzero representative $v_x$ for each direction, with
$v_x=(x,1)$ on the affine chart. A row $(x,a)$ and a column $(y,b)$
are incident when
\begin{equation}\label{eq:inc}
                          N\det(v_x,v_y)=ab .
\end{equation}
Negating the affine column direction gives the sum convention, so it
suffices to bound common columns here. A change of representative
rescales the corresponding label. Applying the same $g\in\mathrm{PGL}_2(E)$ to both parts also
preserves incidence after rescaling, since the norm of the determinant
of a lift of $g$ contributes a common nonzero factor. Two different rows of the same
direction have no common column. Henceforth all row directions are
distinct.

Work over an algebraic closure $F$ of $K$. Let $R$ be the graded
ring whose degree $m$ component consists of the polynomials homogeneous
of degree $m$ in each of $d$ pairs of variables $u_1,\ldots,u_d$.
We call these pairs the slots. For the row $(x_i,a_i)$ put
\[
           \phi_i=\prod_{j=1}^d L_{ij}(u_j),
           \qquad L_{ij}(u)=\det\bigl(v_{x_i}^{q^{j-1}},u\bigr).
\]
These are degree-one elements of $R$. In any one slot the forms
$L_{ij}$ for different rows are pairwise nonproportional.

\begin{lem}\label{lem:evaluation}
Let $Z$ be a finite set of distinct points of a product of projective
spaces over $F$, with a fixed nonzero representative in each factor.
Let $R'$ be the ring of polynomials of equal degrees in the factors.
Suppose degree-one products $\psi_i$ evaluate at each $z\in Z$ to
$a_i b_z$, where $a_i\in F$ is independent of $z$ and $b_z\in F^\times$
is independent of $i$.
Then
\[
                       |Z|\le \dim_F R'/(\psi_i:i).
\]
\end{lem}
\begin{proof}
Evaluate each degree-$m$ polynomial at the representatives and
divide its value at $z$ by $b_z^m$. This defines a ring homomorphism
onto the functions $Z\to F$. For any two distinct points, choose a linear form separating them in
a factor where they differ and forms nonzero at both in all other factors.
The product belongs to $R'_1$. Multiplying such separators gives nonzero
multiples of the individual point indicators.
Filter the function algebra by images of polynomials of degree at most
$m$. Its associated graded algebra is a quotient of $R'$ and still
has dimension $|Z|$, by adding the successive dimension increments.
All $\psi_i$ vanish in this quotient because their evaluations already
belong to degree zero.
\end{proof}

For a common column $(y,b)$ take the representatives $u_j=v_y^{q^{j-1}}$
and $b_z=b$. Distinct columns give distinct points, since the direction
determines the label by~\eqref{eq:inc}. Distinguish one of the $d+2$
products as $f$, number the others $\phi_0,\ldots,\phi_d$, and put
$A=R/(\phi_0,\ldots,\phi_d)$. By the lemma,
\begin{equation}\label{eq:rank}
      |Z|\le \dim_F(A/fA)=\dim_F A-\rk(f:A\longrightarrow A),
\end{equation}
where $f$ acts by multiplication. Lemma~\ref{lem:filtration}
will give $\dim_F A=d!$ and let us bound the rank.

\section{Restriction to the factors of one equation}\label{sec:filter}

We allow slots of arbitrary projective dimensions $b_1,\ldots,b_k\ge1$
for use in Section~\ref{sec:group}. Put $D=\sum b_j$. The polynomials in slot $j$
now have $b_j+1$ variables. For an integer vector $e$ whose entries
differ by at most one, define $M(e)$ in integral degree $m$ by the
multidegree
\[
                            (m+e_1,\ldots,m+e_k).
\]
A negative component gives the zero space. Shifting all $e_j$ together
only shifts the grading. In particular $M(0)$ is the ring graded by
equal degrees.

Take $D+1$ products $\phi_i=\prod_j L_{ij}$, $0\le i\le D$, of
linear forms, one per slot. Assume that in slot $j$ any $b_j+1$ of the
forms are linearly independent. The products act on $M(e)$ by
multiplication, increasing degree by one. Freeness of these modules
over a parameter ring is familiar from the theory of Segre products
\cite{Bruns,Morales}. We give a direct proof to keep the action of an
additional product visible.

\begin{lem}\label{lem:filtration}
The module $M(e)$ is graded free of rank $D!/\prod_j b_j!$ over
the polynomial ring on $D+1$ variables acting by the $\phi_i$.

For $k\ge2$, order the slots so that $e_1\ge\cdots\ge e_k$.
The quotient by all the parameters has a filtration with $k$ successive
pieces. Piece $j$ is the corresponding quotient obtained by dropping
$\phi_0$, restricting slot $j$ to $L_{0j}=0$, and changing the shifts to
\begin{equation}\label{eq:shifts}
                       e'_i=e_i-\mathbf 1_{\{i<j\}} .
\end{equation}
If $b_j=1$, omit that slot and its shift. Another product $f$ satisfying
the same independence condition with the parameters acts on each piece
by restriction, up to a nonzero scalar.
\end{lem}
\begin{proof}
For one slot we have a polynomial ring in a basis of linear forms,
up to a grading shift. Proceed by induction on $D$. Let $F_j$
consist of elements divisible in the ambient polynomial ring by the
first $j$ factors of $\phi_0$.
Then $F_0=M(e)$ and $F_k=\phi_0 M(e)$.

On $F_{j-1}$ divide off the first $j-1$ factors and restrict to
$L_{0j}=0$. The kernel is $F_j$. The earlier divisions account for
\eqref{eq:shifts}, and the shifts still differ by at most one because
they were ordered. The surviving forms in slot $j$ are in the required
linear general position, by adjoining $L_{0j}$ to any $b_j$ of them.

Every polynomial on the smaller space lifts in the same degree. For
$b_j>1$ this is extension from a linear hyperplane followed by restoring
the earlier factors. For $b_j=1$ evaluate at a fixed nonzero vector
$w_j$ on the line $L_{0j}=0$. If $m+e_j\ge0$, use a form of this degree
evaluating to one. If $m+e_j<0$, then $e'_i\le e_j$ for every $i\ne j$
by the order and the spread of the shifts. At least one slot remains,
so the target is zero. Thus $F_{j-1}/F_j$ is the indicated smaller
module before reduction by the remaining parameters. All other
products act by restriction. When $b_j=1$ each remaining parameter
acquires a factor $L_{ij}(w_j)\ne0$, an invertible rescaling.

By induction these pieces are graded free over the polynomial ring in the
remaining $D$ parameters. Their ranks add to
\[
         \sum_{j=1}^k \frac{(D-1)!\, b_j}{\prod_i b_i!}
                         =\frac{D!}{\prod_i b_i!}.
\]
Lifting homogeneous bases successively splits the filtration of
$M(e)/\phi_0 M(e)$ over that ring. Hence setting the remaining
parameters to zero preserves the filtration with the stated pieces.
The splitting need not commute with $f$. The filtration itself does,
since multiplication preserves divisibility.

Finally lift a homogeneous free basis modulo $\phi_0$ to $M(e)$.
It generates by induction on degree, as the module is bounded below.
Any relation has coefficients divisible by the first parameter,
by reduction modulo $\phi_0$. Cancel this parameter using injectivity
of multiplication by $\phi_0$. Iteration proves independence.
\end{proof}

In particular $\dim_F A=d!$. To bound the second term of
\eqref{eq:rank}, we will use that the rank of a map preserving a
filtration is at least the sum of its ranks on the successive pieces.
Indeed independent images on the pieces lift to independent images.

\section{Keeping the configurations distinct}\label{sec:inequivalent}

Return to slots of projective dimension one. In each slot the linear
forms of the parameters and of $f$ give an ordered list of projective
points, one for each row. We call two lists equivalent if a projectivity
in $\mathrm{PGL}_2(F)$ takes each entry of one to the corresponding entry of the other.
The filtration removes both a parameter and a slot. We must choose
the parameter carefully, since two inequivalent lists can become
equivalent when a single entry is removed.

\begin{lem}\label{lem:deletion}
Suppose $k\ge3$ pairwise inequivalent lists each have $k+2$ distinct
entries with the same labels. One label is distinguished. We can delete
a common label other than the distinguished one and keep all the lists
pairwise inequivalent.
\end{lem}
\begin{proof}
If every choice fails, draw an edge for each of the $k+1$ available
labels between two lists made equivalent by deleting it. The associated
projectivity matches every label except the edge label, which it cannot
match.

A cycle of length at most $k-1$ is impossible, including a cycle of two
parallel edges. Compose the projectivities around it, using inverses
where necessary. At least three unused labels are fixed, so the
composite is the identity. But follow the label of the last edge.
Every previous edge transports it correctly and the last one does not.

There must be a cycle since there are $k+1$ edges on $k$ vertices.
If it uses all $k$ vertices, an additional edge gives a shorter cycle.
\end{proof}

\begin{prop}\label{prop:rank}
If $d\ge3$ and the $d$ lists of $d+2$ entries are pairwise inequivalent, then
$\rk(f:A\to A)\ge d!/3$.
\end{prop}
\begin{proof}
At each stage with $k\ge3$ slots use Lemma~\ref{lem:deletion}, keeping
$f$ distinguished. Use the chosen label as the first parameter in
Lemma~\ref{lem:filtration}. All $k$ pieces retain pairwise inequivalent
lists after dropping their respective slots. The next choice of
parameter can be different in different pieces, since only the ideal
of the remaining parameters determines each quotient. Each time we
order the slots by decreasing shift. The nonzero scalar from a
restriction of $f$ leaves its rank unchanged.

After reaching three slots there are $d!/6$ pieces. Up to a common
shift the ordered shifts in each are $000$, $100$ or $110$. In all
three cases, two of the final restrictions give equal shifts in the
two surviving slots. For instance from $100$ the three choices in
\eqref{eq:shifts} give $00$, $00$ and $(0,-1)$, respectively.

Each two-slot piece with equal shifts contributes rank at least one.
After shifting degrees it is the ring of polynomials of equal degrees
in two slots modulo three products. Change coordinates independently
so that the three linear forms in each list represent $\infty,0,1$
in the same order. The three products span the symmetric tensors in
$F^2\otimes F^2$, also in characteristic two. A fourth product belongs
to this span precisely when its two factors are proportional, which
would make the lists equivalent. Thus multiplication by $f$ sends the
class of one to a nonzero element. Adding the contributions gives
$2(d!/6)$.
\end{proof}

\section{Repeated configurations}\label{sec:group}

A repetition may look like the worst possible case for the rank
argument. It also places all the row directions on a projective
line over a smaller field. This allows us to count the original
rational columns much more economically.

\begin{prop}\label{prop:group}
Let $d=r\ell$ with $r,\ell\ge1$. Suppose a projectivity in
$\mathrm{PGL}_2(E)$ takes $d+1$ distinct row directions into
$\PP^1(\F_{q^\ell})$. Then their common neighbourhood
has size at most
\[
                             \frac{r\,d!}{(r!)^\ell}.
\]
\end{prop}
\begin{proof}
Work in the transformed coordinates with representatives of the rows
over the smaller field. Group the $d$ conjugate slots of a column
into $\ell$ blocks according to their indices modulo $\ell$.
The slot with exponent zero belongs to the first block. For
$0\le j<\ell$ represent block $j$ by the degree-$r$ binary form
\[
              B_j(v)=\prod_{h=0}^{r-1}
                      \det\bigl(v,v_y^{q^{j+h\ell}}\bigr).
\]
The coefficients give a point in $(\PP^r)^\ell$. The product of the
evaluations $B_j(v_{x_i}^{q^j})$ equals the norm in~\eqref{eq:inc}.
In each block any $r+1$ of the evaluation functionals are independent,
since a nonzero binary form of degree $r$ cannot vanish at $r+1$
distinct points.

Choose one common column per distinct grouped point.
Lemmas~\ref{lem:evaluation} and~\ref{lem:filtration}, with every
$b_j=r$, bound the number of these points by $d!/(r!)^\ell$.
For each grouped point the original direction $y$ must be a zero of
$B_0$, so there are at most $r$ choices. The direction determines the
column label. This last step uses that the slots are the conjugates of
a single direction.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
In the pairwise inequivalent case apply~\eqref{eq:rank} and
Proposition~\ref{prop:rank}. Otherwise read the lists on the zeros
of the linear forms. Let $\gamma$ match the lists with Frobenius
exponents $q^u$ and $q^{u+h}$, where $0<h<d$. Take $g\in\mathrm{PGL}_2(E)$
sending three rows to $\infty,0,1$. In these coordinates the matching
map is $g^{(q^{u+h})}\gamma(g^{(q^u)})^{-1}$, with powers applied to
coefficients. It fixes all three points and hence is the identity.
Undoing the $q^u$-power map shows that every normalized row direction
is fixed by the $q^h$-power map. Thus they lie in $\PP^1(\F_{q^\ell})$ with
$\ell=\gcd(h,d)<d$. Apply Proposition~\ref{prop:group} to any $d+1$
of the rows. For $\ell=1$ the bound is $d$. Otherwise $r,\ell\ge2$
and $r/(r!)^\ell\le1/2$. Both bounds suffice.
\end{proof}

\section{Six vertices with sixteen common neighbours}\label{sec:sharp}

The quartic upper bound is attained even in the ordinary graph.
One polynomial suffices to exhibit all sixteen neighbours at once.
Its coefficients lie in a field of order $7^4$.

\begin{proof}[Proof of Theorem~\ref{thm:sharp}]
First take $Q=7^{15}$ and work with the norm from $\F_{Q^4}$ to
$\F_Q$. Write $L=\F_7[T]/(T^4+T^2+3T+5)$ and denote the class of $T$
by $u$. For $0\le c<2401$, let $[c]=\sum_{i=0}^3 c_i u^i$, where
$c=\sum_{i=0}^3 c_i7^i$ in base seven. The ring $L$ is a field.
Indeed $u^{2400}=1$ and
\[
          u^{1200}=[6],\qquad u^{800}=[4],\qquad u^{480}=[1478].
\]
Thus $u$ has order $2400$ and every nonzero residue is a unit.
As $4\mid60$, identify $L$ with the subfield of order $7^4$ of $\F_{Q^4}$.

Let $P(X)=\sum_{i=0}^{16}[a_i]X^i$, with coefficients in ascending
order given by
\[
\begin{aligned}
(a_0,\ldots,a_7)&=(2352,2362,262,1106,1887,2364,160,808),\\
(a_8,\ldots,a_{16})&=(970,421,2336,1413,1083,2128,1867,938,1).
\end{aligned}
\]
In $L[X]/(P)$ we have
\begin{equation}\label{eq:cert}
 X^{Q^4}=X,\qquad
 \prod_{j=0}^3\big(X^{Q^j}-[r]^{Q^j}\big)
   =\begin{cases}
       2 & r=0,\\
       5 & r\in\{1,141,291,427\}.
     \end{cases}
\end{equation}
These are finite polynomial calculations. To reproduce them, start
with $X$, take the seventh power sixty times, reducing modulo $P$
after each step, and keep the residues at steps $0,15,30,45$.
For each $r$ subtract the corresponding conjugates of $[r]$ and
multiply the four residues. The accompanying \texttt{sharp.py}
performs exactly this check.

The first identity makes $P$ a divisor of the separable polynomial
$X^{Q^4}-X$. Its sixteen distinct roots $y$ give the columns $(y,1)$.
By the other identities, all are incident with the rows
\[
  (\infty,1),\quad (0,2),\quad (1,5),\quad
  ([141],5),\quad ([291],5),\quad ([427],5)
\]
in~\eqref{eq:inc}, using $v_\infty=(1,0)$ and $N(-1)=1$.

The same configuration works for $q=Q^m$ with $m$ odd.
On $\F_{Q^4}$ the $q$-power map merely permutes the four conjugates
in the norm product, since $\gcd(m,4)=1$. For even $m$ the row
directions would lie in $\PP^1(\F_{q^2})$, where
Proposition~\ref{prop:group} allows at most twelve common columns.
To pass to the ordinary graph, first move all directions into the
affine chart by a projectivity over $E$ with pole outside the configuration.
Translate by $c\in E$ and negate the column directions.
A coincidence $x+c=-(y+c)$ forbids one $c$ per pair since $2$ is
invertible. As $|E|\ge7^{60}>96$, we can keep the vertex sets
disjoint. This gives $K_{6,16}$ in the simple graph, attaining the
bound of Theorem~\ref{thm:main}.
\end{proof}

This example prevents lowering the uniform bound of sixteen for
the full quartic graph. It does not decide whether some other
sequence of fields or a subgraph of positive relative density
can avoid $K_{6,16}$.

\paragraph{Assistance.} AI assisted with the mathematical exploration,
verification and preparation of this note. The upper bound uses no computation.
The sharpness example was found by search and is certified by the
polynomial identities in~\eqref{eq:cert}.

\end{document}